\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor,tikz}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Finite metrics from integer sumsets and difference sets},
 pdfauthor={Mack Grenfell},pdfsubject={Metric approximation, additive combinatorics and undecidability},
 linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex plus -1ex minus -.2ex}
 {1.3ex plus .2ex}{\normalfont\large\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\topic}[1]{\par\medskip\noindent{\color{coal}\bfseries #1.}\enspace}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\calP}{\mathcal P}
\newcommand{\calL}{\mathcal L}
\newcommand{\eps}{\varepsilon}
\newcommand{\eqc}{\doteq}
\newcommand{\lec}{\mathrel{\dot\leq}}
\newcommand{\gec}{\mathrel{\dot\geq}}

\newcommand{\rk}{\operatorname{rk}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Finite metrics from integer sumsets\\[1pt]and difference sets\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
Which finite metrics can be approximated, up to scale, by the logarithms
of pairwise difference set sizes after subtracting the mean of the two
logarithmic set sizes? Every metric whose largest distance is at most
three times its smallest positive distance qualifies. At diameter four,
even for bipartite graphs with unit edges, the question is undecidable.
The same conclusions hold for sumsets. The positive constructions use
symmetric sets of equal size. The converse allows arbitrary finite
nonempty sets of integers. Its main step recovers an almost entropic
rank function from distances in two layers of a graph, even when
uniform sampling misses much of a difference set.\par
\endgroup

\section{The approximation problem}
Let $d$ be a metric on a finite set $I$. Assign to each $i\in I$ a finite
nonempty set $A_i\subset\Z$. For distinct labels put
\[
 D^\pm_{ij}=2\log |A_i\pm A_j|-\log |A_i|-\log |A_j|.
\]
Fix one sign throughout. We say $d$ is \emph{approximable} for this sign
if for every $\eps>0$ there are such sets and one number $c>0$ with
\begin{equation}\label{approx}
 |D^\pm_{ij}-c\,d(i,j)|\le \eps c\qquad(i\ne j).
\end{equation}
The sets and $c$ can change with $\eps$. Since the metric is fixed and
finite, using relative errors on distinct pairs gives the same definition.
No diagonal measurements are made. The minus sign gives twice the
Ruzsa distance. We assume no triangle inequality for the plus sign.

\begin{theorem}\label{main}
For either choice of sign the following hold.
\begin{enumerate}
\item Every finite metric with positive distances in $[a,3a]$ for some
$a>0$ is approximable. One may use sets $A_i=-A_i$ of equal size.
\item On finite connected bipartite graphs of diameter four, the set of
graphs whose shortest-path metrics are approximable is not computably
enumerable. This remains true if all sets must be symmetric about zero
and of equal size.
\end{enumerate}
\end{theorem}

In particular the transition for unweighted connected graphs is sharp.
The theorem leaves open the general aspect ratio range between three
and four. It concerns approximation at arbitrarily small error and gives
no decision result for exact equality.

\topic{Two uses of a small part of a set}
Consider two boxes, one of which has negligible size compared with the
other. The smaller box may still supply most of the sums with a third
box if its directions are different. We use this freedom to prescribe
distances one pair at a time. In the converse it becomes an obstacle.
A sum chosen uniformly on the sumset can behave quite differently from
a sum of independent uniform samples. We use both laws in the same
argument. Along a shortest path, a uniform endpoint sum forces the
independent samples at two interior vertices to have nearly maximal
sum entropy. For some longer pairs we keep the endpoint representatives
themselves.

For example, take $B=\{1,\ldots,n^2\}$ and
$A=B\cup n^3\{1,\ldots,n\}$ for $n\ge3$. Then $|A+B|\ge n^3$,
while the sum of independent uniform samples has entropy at most
$2\log n+O(1)$. Condition on whether the sample from $A$ lies in $B$.
The other event has probability $1/(n+1)$ and the conditional sum has at most $n^3$ values on that event.

\topic{Background}
Tao's entropy version of Ruzsa distance uses independent copies
\cite{tao}. Green, Manners and Tao \cite[Section~1.1]{gmt} compare it
with the maximum over couplings. Lau and Nair \cite[Section~II]{ln}
use couplings in passing between cardinality and entropy inequalities.
Another distinction important here is that the entropy of sums of
independent variables is submodular, whereas the logarithm of sumset
size need not be \cite[Corollary~2.6 and Section~3]{mmt}.

The undecidability input comes from the work of K\"uhne and Yashfe
\cite{ky} on matroid representation and Yashfe \cite{y} on limits of
entropy functions. Chen \cite{chen,images} studies validity of linear
inequalities and linear images of entropy and rank cones. Our input is
a single graph. Its distances prescribe only pair measurements, with
no auxiliary entropy coordinates available to the decision procedure.
We give the reduction from rank data to these measurements explicitly.

\section{Prescribing the short distances}\label{short}

For a subset $S$ of a finite coordinate set let $B_R(S)$ be the box
of integer vectors supported on $S$ with all entries in $[-R,R]$.
Suppose label $i$ has a finite family $\mathcal S_i$ of supports,
the largest of size $D$ at every label. For the unions of their boxes,
\begin{equation}\label{box}
 \lim_{R\to\infty}\frac{D^\pm_{ij}}{2\log R}
   =\max_{S\in\mathcal S_i,\,T\in\mathcal S_j}|S\cup T|-D.
\end{equation}
Indeed a pair of boxes sums to a set between the boxes of radii $R$
and $2R$ on the union. A fixed finite union has the largest exponent
of its members. To work in $\Z$, send a vector $(x_k)_{k=0}^{m-1}$ to
$\sum_k x_k M^k$ with integer $M>4R$. This is injective on the full
box of radius $2R$ by reduction modulo $M$ and induction, so it
preserves all the counts.

If each family has a unique largest support, called its core, and $D>0$,
we can equalize the sizes. Retain the core box of radius $\lfloor R/2\rfloor$
and all smaller supports' boxes of radius $R$. Their union has size at most
$(2R+1)^D$ for large $R$. Fill to that size from the full core in opposite
pairs, possible since both sizes are odd. The smaller radius changes no
exponent in \eqref{box}.

\begin{proof}[Proof of Theorem~\ref{main}\,(1)]
Rescale to $1\le d(i,j)\le3$ off the diagonal. We may suppose that
there are at least two points and that all distances are rational.
Indeed rounding up to multiples of $1/m$ preserves the triangle
inequality and the bounds, and tends to the given metric. We describe
coordinates by intervals of rational length. At the end multiply all
lengths by a common denominator $q$ and take that many coordinates.

Use a pool $B$ of length $b$ containing disjoint unit intervals $I_k$
for the labels, and extra intervals specified below. The core at $i$
is $B\setminus I_i$, of length $D=b-1$. Two distinct cores cover $B$.
For each unordered pair $\{i,j\}$ introduce two more supports, one
at $i$ and one at $j$. Call these partners and put
$\delta=(d(i,j)-1)/2\in[0,1]$. Each partner gets its own disjoint
interval of length $\delta$ outside $B$.

Inside $B$ the partner at $i$ takes all of $I_i$ and omits from
$I_k$, for $k\ne i$, a segment of length
\[
                         (1+\delta-d(i,k))_+.
\]
Use the same rule at $j$, placing the two omissions at opposite ends
of each interval. Each omission has length at most one. When both are
positive their sum is
\[
 2+2\delta-d(i,k)-d(j,k)\le 2+2\delta-d(i,j)=1.
\]
Thus the partners cover all the unit intervals.

For each pair of extra supports that are not partners, include in $B$
a fresh interval of length two omitted by just those two supports.
For each extra support include one more interval of length three
omitted only by it. All cores include these intervals. Each extra
support now has length at most $b+1-3<D$. Partners have union length
$b+2\delta=D+d(i,j)$, and nonpartners among the extra supports have
union length at most $b+2-2=b$. The union of the extra support at $i$
with the core at $k\ne i$ has length
\[
 b+\delta-(1+\delta-d(i,k))_+\le D+d(i,k).
\]
The maximum in \eqref{box} after clearing denominators is therefore
$q(D+d(i,j))$ with core size $qD$. Taking $c=2q\log R$ for the
rescaled metric proves the assertion.
\end{proof}

\begin{proposition}\label{two}
For a connected graph on at least two vertices, its distance truncated
at three admits approximations by unions of just two symmetric boxes
per vertex, with all unions of the same size.
\end{proposition}
\begin{proof}
Use a pool $B$ with one coordinate per vertex and two per edge.
Let $\Delta$ be the maximum degree. Also include in $B$ a private
block of $3(\Delta-\deg i)$ coordinates for each $i$. Put $D=|B|-1$.
Take $U_i=B\setminus\{i\}$. Form $V_i$ by deleting from $B$ the open
neighbourhood $N(i)$, both coordinates of every incident edge and
the private block of $i$, then adding one fresh coordinate $e_i$ outside
$B$, distinct for each vertex.
Now $|V_i|=D+2-3\Delta<D$ and $|U_i\cap V_i|=D-3\Delta$.
Consequently the two-box unions have equal cardinalities even before
any adjustment.

For $i\ne j$ the core union has size $D+1$, and $|V_i\cup U_j|$ is
$D+1$ on edges and $D+2$ otherwise. Counting common omissions gives
\[
 |V_i\cup V_j|=D+3-|N(i)\cap N(j)|-2\mathbf 1_{\{i,j\}\in E}.
\]
The maximum is $D+1$ on edges, $D+2$ at distance two and $D+3$
at larger distances. Apply \eqref{box}.
\end{proof}

\section{The rank data needed for the reduction}\label{rank}

A \emph{plane} here consists of a finite point set $\calP$ and a
collection $\calL$ of proper subsets called lines. Each line contains
at least two points and each pair of distinct points is on exactly one
line. We require a noncollinear triple. Its rank function $r$ takes
value zero on the empty set, one on singletons, two on larger collinear
sets and three otherwise. This is a simple matroid of rank three.
In the exchange axiom the only case needing a choice is extending a
pair from a noncollinear triple, and some member of the triple lies off
the line of the pair.

We use two additional properties.
\begin{enumerate}
\item[(a)] The graph on points joining those sharing a line with at
least three points is connected.
\item[(b)] There are three noncollinear points $b_1,b_2,b_3$ such that
every other point lies on a line through two of them.
\end{enumerate}
Call $r$ \emph{rationally approximable by subspaces} if there are
arrangements $(W_p)_{p\in\calP}$ of subspaces over $\Q$, at integer
scales $n\to\infty$, satisfying
\begin{equation}\label{lin}
 \dim\sum_{p\in S}W_p=n r(S)+o(n)\qquad(S\subseteq\calP).
\end{equation}
We call a set function \emph{almost entropic} if it is in the closed
cone of joint entropy profiles $S\mapsto H((X_p)_{p\in S})$ of finite
random variables. This agrees with the closure definition in
\cite[Section~2]{y}. Indeed independent products add profiles, and
an independent switch of probability $\lambda/m$ revealing $m$ copies
and otherwise a constant gives a limit of $\lambda$ times a profile.
Include the switch in every output, so its entropy is the only extra
term on nonempty sets.

\begin{lemma}\label{list}
There is a fixed finitely presented group $\Gamma$ with undecidable
word problem and an algorithm producing from a word $w$ a finite list
of planes satisfying (a) and (b) with the following properties.
\begin{enumerate}
\item If $w\ne1$ in $\Gamma$, some plane on the list satisfies \eqref{lin}.
\item If any plane on the list has almost entropic rank, then $w\ne1$.
\end{enumerate}
\end{lemma}

\begin{proof}
We detail the finite list reduction of K\"uhne and Yashfe
\cite[Section~9]{ky} and Yashfe \cite[Section~7]{y} to specify the
field and the shape of the planes. Fix a torsion-free finitely presented
sofic group with undecidable word problem \cite[Theorem~2.11]{ky}.

\topic{The list}
Use a finite alphabet containing an identity symbol $e$, the generators,
and symbols for the successive products in the defining relators and
in $w$. Include formal inverses, fixing $e$ under inversion. Record a
multiplication $ab=c$ by the triple $(a,b,c^{-1})$, meaning that the
ordered product is the identity. Start each word at $e$ and identify
the last symbol of each defining relator with $e$. Denote the end
symbol for $w$ by $x$. Enumerate all identifications respecting inversion
with $x\ne e$ in the resulting alphabet $S$. For each, enumerate all
subsets $\mathcal R\subseteq S^3$ containing the recorded triples and
$(s,s^{-1},e)$ for every $s$, closed under cyclic rotation and reversal
with inversion.

Take three points $b_i$ and, for each $i<j$ in $\{1,2,3\}$, one copy
$\{s_{ij}:s\in S\}$ of $S$. Use $s_{ji}=(s^{-1})_{ij}$. Prescribe the
lines
\[
 \{b_i,b_j\}\cup\{s_{ij}:s\in S\},\qquad
 \{s_{ij},t_{jk},u_{ki}\}\quad ((s,t,u)\in\mathcal R)
\]
for distinct indices, discarding repeated lines. Reject the choice if
two different prescribed lines share two points. Add all remaining
pairs as two-point lines. The three long sides give (a) and (b).

\topic{Reading a group}
This is the rank-three partial Dowling geometry of
\cite[Definition~21]{y}. In particular, each $s_{ij}$ has rank one,
is independent of either endpoint, and lies in their closure. The
required coherence triples come from $(s,s^{-1},e)$.
If the rank is almost entropic, Yashfe's group construction gives a
group with elements $[s]$ satisfying
\[
 [e]=1,\qquad [s^{-1}]=[s]^{-1},\qquad
 [s][t][u]=1\quad ((s,t,u)\in\mathcal R).
\]
More explicitly, Theorem~37 of \cite{y} lifts the geometry to rank
four, Lemma~31 makes a relation witnessed on the old three indices a
relator there, and Theorems~34 and~36 give the extension closed under
products and the group of parallelism classes. By Definition~35 and
Theorem~32 there, equality of two classes would give joint rank one
on side $12$. Thus $[x]\ne[e]$. The recorded products give a
homomorphism from $\Gamma$ taking $w$ to $[x]$. This proves the second
implication.

\topic{Permutation matrices over the rationals}
If $w\ne1$, identify symbols exactly by equality in $\Gamma$ and take
all triples with product one there. This choice occurs in the list
since two entries determine the third by cancellation. Only the proof
of existence uses these actual equalities.

By soficity \cite[Definition~2.10]{ky} take permutations on $n$ letters
approximating multiplication in $\Gamma$ on increasing finite sets
with normalized Hamming errors tending to zero. Take the identity
exactly and inverse permutations for inverse elements, changing
$o(n)$ values for each fixed element. This is possible by approximate
multiplicativity and torsion-freeness. Disjoint repetitions allow
$n\to\infty$. Use row vectors and permutation matrices $T_s$ acting on
the right, choosing the convention in which $T_sT_t$ approximates
$T_{st}$. For each fixed product of letters, its permutation matrix $T$
satisfies
\begin{equation}\label{cycles}
 \rk(T-I)=
 \begin{cases}
 o(n)&\text{if the product is the identity},\\
 n-o(n)&\text{otherwise}.
 \end{cases}
\end{equation}
Indeed, in the second case every fixed positive power of the product
is nonidentity. The corresponding power of the permutation fixes only
$o(n)$ letters. For fixed $m$ the cycles of length at most $m$ thus
cover $o(n)$ letters, and there are at most $n/m$ longer cycles. The
dimension of the fixed space equals the number of cycles. In the first
case the permutation moves only $o(n)$ letters.

In the direct sum of three copies of $\Q^n$ use the axes for $b_i$ and
the space with entries $v,-vT_s$ in slots $i,j$ and zero elsewhere for
$s_{ij}$. Reversing the slots inverts the matrix. Two distinct spaces
span $2n+o(n)$ dimensions. For two symbols on one side this follows
from \eqref{cycles} applied to $T_sT_t^{-1}$, and for different sides
it follows by inspecting the other two slots. A pair on one side
spans that coordinate plane up to $o(n)$ dimensions, so any third
point outside the side raises the dimension to $3n+o(n)$ by projection
to the remaining slot. This handles all triples with an axis, as well
as those using one side twice. For a triple on three different sides
without axes, a dependence is specified by a row vector
$v=vT_sT_tT_u$, by elimination around $ij,jk,ki$. Equation~\eqref{cycles}
gives precisely the prescribed triple ranks after normalization. Larger
sets on a side have rank two in the limit, and every noncollinear set
contains a noncollinear triple. This proves \eqref{lin}.
\end{proof}

\section{A graph with two layers}\label{graph}

Given a plane as above, make a graph with four levels
\[
                  O,\quad \calP,\quad \calL,\quad T .
\]
Join $O$ to all points, each point to its incident lines, and all lines
to $T$. Call the levels $0,1,2,3$. For a vertex $F$ identify its
underlying point set with $\varnothing$, a singleton, a line or $\calP$
as appropriate. The distance in this graph is
\begin{equation}\label{flat}
               2r(F\cup J)-r(F)-r(J).
\end{equation}
Indeed, comparable sets have distance the difference of levels.
Two distinct points or two distinct lines have distance two. A
nonincident point and line have distance three by parity and a route
through $O$.

Make a second copy interchanging the roles of $O,T$ and identifying
just these two vertices. Let $G$ be the resulting graph. Distances
within a copy are unchanged, since travelling between the two common
vertices costs three in either copy. From a vertex of level $i$ to a
vertex of level $j$ in the other copy, with levels local to each copy,
the distance is
\begin{equation}\label{cross}
                  \min(i+3-j,3-i+j)=3-|i-j|.
\end{equation}
Reverse the colouring on the second copy to see bipartiteness.
Finally form $H=G\square K_2$, two layers of $G$ with matching
edges between corresponding vertices. Distances add in a Cartesian
product, so $H$ is bipartite of diameter four.

\begin{lemma}\label{positive}
If \eqref{lin} holds, $H$ is approximable for both signs using the
same symmetric sets of equal size.
\end{lemma}
\begin{proof}
For subspaces let $\rho(U,W)=2\dim(U+W)-\dim U-\dim W$.
Use $U_F=\sum_{p\in F} W_p$ in the first copy. By \eqref{flat} the
distances agree with the required ones at scale $n$ up to $o(n)$.
Write $V=U_T$ of dimension $m=3n+o(n)$, and in the second copy use
$L(U_J^\perp)$ where $\perp$ denotes annihilator in $V^*$ and
$L:V^*\to V$ is a common isomorphism. This exchanges zero and $V$
and preserves $\rho$. Choose $L$ so that for every $F,J$,
\[
 \dim(U_F\cap L(U_J^\perp))=\max(0,\dim U_F-\dim U_J).
\]
For a fixed pair this is attained by sending a basis to a basis in
suitable position. A maximal minor witnessing that position is a
nonzero polynomial in $L$. The product of finitely many such minors
and the determinant is nonzero and can be kept nonzero over $\Q$.
The cross distance is now $m-|\dim U_F-\dim U_J|$, as needed
in \eqref{cross}. Add a common new $n$-dimensional direct summand
to the spaces of the second layer alone. This adds exactly $n$ to
the distances between layers.

In the full ambient space $E$ replace each resulting $U$ by
$U\oplus U^\perp\subset E\oplus E^*$. All dimensions become $\dim E$,
and distances double. For each new space choose a rational basis and
clear denominators. Take all linear combinations of its basis vectors
with integer coefficients of absolute value at most $R$. These sets
have the same size $(2R+1)^{\dim E}$ and are symmetric.
If two spaces sum to dimension $k$, the sum of their boxes has
cardinality between $(2R+1)^k$ and $C R^k$ for $R\ge1$. Use $k$
independent vectors for the lower bound and project injectively onto
$k$ coordinates for the upper bound. Here $C$ may depend on the
arrangement. Encode in $\Z$ as in Section~\ref{short}, increasing
the base to exceed twice the largest absolute coordinate in any box
or pair sum. For each $n$ take $R$ sufficiently large that dividing
the measurements by $\log R$ recovers the doubled distances within
one. Then use scale $2n\log R$ and let $n$ tend to infinity.
\end{proof}

\section{What the interior of a path measures}\label{paths}

For the converse, assume \eqref{approx} for $H$ along a sequence
$\eps\to0$. Write $a_i=\log|A_i|$ and put
\[
                w_{ij}=\tfrac12(a_i+a_j+c\,d(i,j)).
\]
Thus $\log|A_i\pm A_j|\eqc w_{ij}$, where $\eqc$ denotes equality
up to $o(c)$ along the sequence. Use $\lec,\gec$ for the corresponding
one-sided bounds. We never assume a bound on $a_i/c$. All chains of
estimates below have fixed finite length. At every vertex take an
independent uniform variable $X_i$ on $A_i$, called the ordinary
variable there.

\begin{lemma}\label{segment}
Let $p,i,j,q$ occur in this order on a shortest path, all distinct,
with gaps allowed. Choose a uniform element of $A_p\pm A_q$ and fix
one pair of representatives $(U,W)$ for each value, independently
of the ordinary variables. Then
\[
 H(U\pm X_i)\eqc w_{pi},\qquad H(X_i\pm X_j)\eqc w_{ij},\qquad
 H(X_j\pm W)\eqc w_{jq}.
\]
\end{lemma}
\begin{proof}
The three successive differences telescope. For sums use the first
minus the second plus the third. In either case we recover the chosen
endpoint value, hence its two representatives and both interior
variables. The joint entropy of the three measurements is therefore
$\log|A_p\pm A_q|+a_i+a_j$. Their separate log support bounds add
to this up to $o(c)$ since
\[
                 w_{pi}+w_{ij}+w_{jq}=w_{pq}+a_i+a_j.
\]
Subadditivity leaves at most $o(c)$ for each nonnegative entropy
deficit.
\end{proof}

We use the first layer of $H$ from now on, except to extend paths.
Within each copy of the four-level graph, every pair at distance
one or two can be placed in the interior as in Lemma~\ref{segment}.
Indeed each comparable pair lies on a path from bottom to top, and
one can extend at a missing end by a vertical edge. For distinct
points choose a line through one missing the other, extending their
path through the bottom by one edge to length three. Such a line
exists by taking a point off their common line. For two lines take
a point on one missing the other and use the path through the top.
In both cases extend at the other end by a vertical edge. Consequently
\begin{equation}\label{shortent}
 H(X_i\pm X_j)\eqc w_{ij}\qquad
          (1\le d(i,j)\le2\text{ within a copy}).
\end{equation}

\topic{Two identities for set functions}
For a set function $h$ write juxtaposition for union of labels,
$h(B\mid C)=h(BC)-h(C)$ and
$I_h(A;B\mid C)=h(A\mid C)-h(A\mid BC)$. Define
$D_h(i,j)=2h(ij)-h(i)-h(j)$. Direct expansion gives
\begin{equation}\label{slack}
 \tfrac12(D_h(i,j)+D_h(j,k)-D_h(i,k))
             = I_h(i;k\mid j)+h(j\mid ik).
\end{equation}
Also,
\begin{equation}\label{common}
 h(Z\mid C)\le I_h(A;B\mid C)+h(Z\mid CA)+h(Z\mid CB)
\end{equation}
whenever $I_h(A;B\mid CZ)\ge0$ and $h(Z\mid CAB)\ge0$.
Indeed the difference between right and left is the sum of these
two quantities. We use the chain rule for $I_h$, obtained by
telescoping its definition.

\section{Recovering differences from sums}\label{signs}

For difference sets, \eqref{shortent} already has the sign we need.
For sumsets, we show that the entropy cost of adding an independent
copy of any ordinary variable in the first layer is $o(c)$. This
assertion concerns entropy alone.

\begin{lemma}\label{sign}
Under the plus assumption, $H(X_i+X'_i)\eqc a_i$ for every first-layer
vertex and an independent copy $X'_i$. In particular
$H(X_i-X_j)\eqc w_{ij}$ for the pairs in \eqref{shortent}.
\end{lemma}
\begin{proof}
Use capital letters for vertices and also their ordinary variables.
Fix $X$ in one copy and find a square $X,A,Y,B$ in cyclic order
and a neighbour $L$ of $X$ with $d(L,Y)=3$. For the bottom $X$,
take a line $Y$, two points on it and a point $L$ off it. For a
point $X$, take another point $Y$, their line and the bottom,
and a second line $L$ through $X$. For a line $X$, take another
line $Y$ through a point of $X$, that point and the top, and a
second point $L$ of $X$. The top can play the bottom in the other
copy. In these squares both diagonals have length two and
$d(L,A)=d(L,B)=2$.

Let $V$ be the vertical neighbour of $Y$, and choose $(U,W)$ from a
uniform sum at $L,V$ as in Lemma~\ref{segment}. Use the same pair
throughout this proof. The paths through $A$ in Figure~\ref{fig:paths},
with interior vertices $X,A$ or $A,Y$, and their versions through $B$,
give
\begin{equation}\label{upperU}
 H(U+X)\eqc w_{LX},\qquad H(U+A)\eqc w_{LA},\qquad
 H(U+B)\eqc w_{LB}.
\end{equation}
The pair $U-Y,Y+W$ determines $U+W$ and hence $U,W,Y$. As
$H(Y+W)\lec w_{YV}$, this gives a bound of the opposite sign,
\begin{equation}\label{lowerU}
 H(U-Y)\gec w_{LV}+a_Y-w_{YV}=w_{LY}.
\end{equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
 dot/.style={circle,fill=black,inner sep=1.75pt},
 endpt/.style={circle,draw=black,fill=white,line width=.85pt,inner sep=2.4pt}]
\begin{scope}
\coordinate (L) at (0,0);
\coordinate (X) at (1.45,0);
\coordinate (A) at (2.85,.9);
\coordinate (B) at (2.85,-.9);
\coordinate (Y) at (4.25,0);
\coordinate (V) at (5.7,0);
\draw[line width=.95pt] (L)--(X)--(A)--(Y);
\draw[line width=.6pt] (X)--(B)--(Y);
\draw[line width=.85pt,dashed] (Y)--(V);
\node[endpt,label=above:{$L$},label=below:{$U$}] at (L) {};
\node[dot,label=above:{$X$}] at (X) {};
\node[dot,label=above:{$A$}] at (A) {};
\node[dot,label=below:{$B$}] at (B) {};
\node[dot,label=above:{$Y$}] at (Y) {};
\node[endpt,label=above:{$V$},label=below:{$W$}] at (V) {};
\end{scope}
\begin{scope}[xshift=7.55cm]
\coordinate (P) at (0,0);
\coordinate (O) at (1.85,0);
\coordinate (R1) at (1.85,1.02);
\coordinate (R2) at (1.85,-1.02);
\coordinate (Q1) at (3.7,.7);
\coordinate (Q2) at (3.7,-.7);
\coordinate (N) at (5.55,0);
\draw[line width=.55pt] (P)--(R1)--(Q1) (P)--(R2)--(Q2);
\draw[line width=.95pt] (P)--(O)--(Q1)--(N) (O)--(Q2)--(N);
\node[endpt,label=left:{$P^*$}] at (P) {};
\node[dot,label=below:{$O$}] at (O) {};
\node[dot,label=above:{$R_1$}] at (R1) {};
\node[dot,label=below:{$R_2$}] at (R2) {};
\node[dot,label=above:{$Q_1$}] at (Q1) {};
\node[dot,label=below:{$Q_2$}] at (Q2) {};
\node[endpt,label=right:{$N^*$}] at (N) {};
\end{scope}
\end{tikzpicture}
\small
\caption{At left the dashed edge changes layers. The representatives
$U,W$ at the open circles have uniform sum. At right the four paths
of length three connect representatives at a point and a line missing
it, as used in Lemma~\ref{noninc}.}
\label{fig:paths}
\end{figure}

\topic{The sum across the square}
For independent variables including $U$ and independent copies of
ordinary variables use $h(S)=H(\sum_{i\in S}X_i)$, writing $U$ itself
for the variable at its label. This is increasing and submodular
\cite[Corollary~2.6]{mmt}. Indeed each increment equals the mutual
information between the added variable and the new sum. Adding
independent noise can only decrease this information. Thus both
terms on the right in \eqref{slack} are nonnegative.
By \eqref{shortent}, the four triangles of the square are tight for
$D_h$ up to $o(c)$. Equation~\eqref{slack} gives
\[
 h(XY\mid AB)\eqc h(AB\mid XY)\eqc0,\qquad I_h(A;B\mid X)\eqc0.
\]
For instance $X$ and $Y$ can each be adjoined to $AB$ at cost $o(c)$,
so the same holds jointly by submodularity. These relations persist
when any of the four variables are replaced by independent copies.

Put $M=A+B$ and $M'=A'+B'$. Adjoin $X,Y$ to $AB$ and then $A',B'$
to the result. Since $h(A'B'\mid XY)\eqc0$,
\[
                 H(M+M')\eqc H(M).
\]
For independent $S,T,T'$ with $T'$ a copy of $T$, the entropic Ruzsa
triangle inequality \cite[(16)]{tao} gives
\begin{equation}\label{flip}
 |H(S+T)-H(S-T)|\le H(T+T')-H(T).
\end{equation}
Indeed, for independent $F,G,J$,
\[
 H(F-G)+H(J)\le H(F-J)+H(J-G).
\]
To see this, take the joint entropy of the two differences on the right. They determine $F-G$ and
retain at least $H(J)$ conditional entropy given $F-G$, by further
conditioning on $F,G$. Use $F=S$, $G=T$, $J=-T'$ and then
$G=-T$, $J=T'$.

By \eqref{flip}, $H(U+M)\eqc H(U-M)$. Adding $-Y$ to $-M$ costs
$o(c)$ by the square, so it costs at most that much after adding
the independent $U$. Hence
\[
 H(U+M)\eqc H(U-M-Y)\ge H(U-Y)\gec w_{LY}.
\]
On the other hand $h(XAB)\eqc h(XY)\eqc w_{XY}$, since $AB$ and
$XY$ determine one another in $h$ up to $o(c)$. We obtain
\begin{equation}\label{ibound}
 0\le I_h(U;AB\mid X)
 \lec w_{LX}+w_{XY}-a_X-w_{LY}=0.
\end{equation}
Here $h(UXAB)\ge H(U+M)$, and the last equality uses the path from
$L$ to $Y$ through $X$.

\topic{Returning to a single vertex}
For an independent copy $X'$, the triangle with endpoints $U,A$
and middle $X'$ is tight. Indeed its half slack is
$H(U+X')+H(X'+A)-a_X-H(U+A)\eqc0$ by \eqref{upperU}.
No estimate of $H(U)$ is needed. Thus $h(X'\mid UA)\eqc0$, and
likewise $h(X'\mid UB)\eqc0$. Also $h(X'\mid AB)\eqc0$ by the square.
Consequently
\[
 I_h(U;AX'\mid X)\le I_h(U;AB\mid X)+h(X'\mid AB)\eqc0
\]
by the chain rule. It follows that
$h(X'\mid XA)=I_h(U;X'\mid XA)+h(X'\mid XAU)\eqc0$.
The same holds with $B$ in place of $A$. Apply \eqref{common} with
$Z=X'$ and $C=X$ to conclude $h(X'\mid X)\eqc0$. This is the
claimed estimate. Applying \eqref{flip} once more gives the second
assertion.
\end{proof}

\section{Long pairs and ordinary variables}\label{long}

For the minus problem put $Z_i=X_i$. For the plus problem multiply
$X_i$ by a sign alternating on the two colour classes of $H$ to obtain
$Z_i$. In both cases, within each copy,
\begin{equation}\label{signed}
 H(Z_i-Z_j)\eqc w_{ij}\qquad (1\le d(i,j)\le2)
\end{equation}
by \eqref{shortent} and Lemma~\ref{sign}. On edges the signed
difference is, up to overall sign, the measured operation even for
nonuniform inputs.

\topic{Relative positions}
Besides the ordinary variables allow two extra labels, called stars,
at two distinct vertices. Their values belong to the corresponding
signed sets. They may be dependent on one another but are jointly
independent of all ordinary variables. At a star use the same $a_i$
as at its vertex, regardless of its distribution. For every nonempty
label set $S$ put
\begin{equation}\label{positions}
 h(S)=H\big((Z_i-Z_j)_{i\in S}\big)-\sum_{i\in S} a_i,
 \qquad j\in S.
\end{equation}
The choice of anchor $j$ is immaterial by an invertible change of
coordinates. In particular
\[
 h(i)=-a_i,\qquad D_h(i,k)=2H(Z_i-Z_k)-a_i-a_k.
\]
We use only two positivity properties of this function.
\begin{enumerate}
\item $I_h(A;B\mid C)\ge0$ for disjoint label sets with $C\ne\varnothing$.
Anchor in $C$ and use submodularity of joint entropy. The subtracted
terms cancel.
\item $h(i\mid C)\ge0$ when $C\ne\varnothing$ and $i$ is an ordinary
label outside $C$. Indeed the entropy increment before subtraction
is at least $a_i$, by further conditioning on all variables of $C$.
\end{enumerate}
Thus \eqref{slack} gives a triangle inequality whenever the middle
label is ordinary, including when both endpoints are stars. This
distinction matters because a star may have very small entropy.

\begin{lemma}\label{noninc}
Fix either copy, with local bottom $O$. For every ordinary point $P$
and ordinary line $N$ missing it,
\[
                         I_h(P;N\mid O)\eqc0.
\]
\end{lemma}
\begin{proof}
Take a uniform signed difference of the sets at $P,N$ and choose a
fixed representative pair $P^*,N^*$ for each value. This difference
has the measured support size since the distance is three, so
$D_h(P^*,N^*)\eqc3c$. Every edge on a shortest path between these
stars with ordinary interiors has $D_h\lec c$ by the support bound.
The triangle inequality just proved forces equality up to $o(c)$ on
each edge and each subpath. Indeed, one may replace a subpath by
its endpoint distance and apply the same upper bounds on the rest.
Both terms in \eqref{slack} for any ordered triple along the path
therefore vanish up to $o(c)$.

Choose two different points $Q_1,Q_2$ on $N$, and write $R_i$ for
the line joining $P,Q_i$. Use the paths at right in Figure~\ref{fig:paths},
\[
 P^*,O,Q_i,N^*,\qquad P^*,R_i,Q_i,N^*\qquad (i=1,2).
\]
They give
\begin{equation}\label{stars}
 I_h(P^*;N^*\mid O)\eqc0,\quad h(Q_1Q_2\mid ON^*)\eqc0,\quad
 h(R_i\mid P^*Q_i)\eqc0.
\end{equation}
By \eqref{signed} and \eqref{slack} on ordinary distance-two paths,
\begin{equation}\label{plain}
 h(P\mid OR_i)\eqc0,\quad h(N\mid Q_1Q_2)\eqc0,\quad
 I_h(Q_1;Q_2\mid O)\eqc0.
\end{equation}

Put $Q=Q_1Q_2$. First,
\[
 I_h(P^*;Q\mid O)\le I_h(P^*;N^*\mid O)+h(Q\mid ON^*)\eqc0.
\]
This follows by adjoining $N^*$ on the right of the mutual information
and using $h(Q\mid ON^*P^*)\ge0$. It follows by the chain rule that
\[
 I_h(Q_1;Q_2\mid OP^*)\le I_h(Q_1;Q_2\mid O)+I_h(P^*;Q\mid O)\eqc0.
\]
Second, $h(P\mid OP^*Q_i)\le h(R_i\mid P^*Q_i)+h(P\mid OR_i)\eqc0$.
Use \eqref{common} with $C=OP^*$, $A=Q_1$, $B=Q_2$ and $Z=P$ to get
$h(P\mid OP^*)\eqc0$. Finally,
\[
 I_h(P;N\mid O)
 \le h(P\mid OP^*)+I_h(P^*;Q\mid O)+h(N\mid Q)\eqc0,
\]
by adjoining $P^*$ and $Q$ on the respective sides. All discarded
increments here add ordinary variables. The conclusion contains no
stars, so different nonincidences can use different representatives.
\end{proof}

\section{From relative positions to ranks}\label{finish}

Fix the local bottom $O$ of one copy. For its ordinary point and
line labels set $f(S)=h(S\mid O)$. This is a polymatroid, meaning
an increasing submodular function with $f(\varnothing)=0$. We need
the stronger assertion that it is almost entropic.

\begin{lemma}\label{balance}
For independent uniform variables on finite signed sets,
the function $f$ just defined is almost entropic.
\end{lemma}
\begin{proof}
Put $Y_i=Z_i-Z_O$. Then
\[
 f(S)=H(Y_S)-\sum_{i\in S}a_i=I(Z_O;Y_S),
 \qquad Y_S=(Y_i)_{i\in S}.
\]
The second equality uses conditional independence. We include the
short argument for this case of entropy balancing, following the
colouring proof in \cite[Lemma~5]{chen} of Chan's balancing theorem.

Write $m_i=\exp(a_i)$, using natural logarithms. Given $Z_O$ and
all the other observations, $Y_i$ is uniform on $m_i$ values.
Colour its alphabet independently and uniformly with $m_i$ colours.
On any such conditional support the expected sum of squared colour
frequencies is at most $2/m_i$, by counting pairs of equal colours.
Entropy dominates minus the logarithm of this sum. By Jensen's
inequality and averaging, there is a deterministic colouring $C_i$
of $Y_i$ with
\[
 H(C_i\mid Z_O,Y_{-i})\ge a_i-\log2.
\]
Choose each colouring separately. In the chain expansion of
$I(Y_S;(C_i)_i)$ the term for $i\in S$ lies between $a_i-\log2$
and $a_i$, since earlier colours are functions of $Y_{-i}$.
For $i\notin S$ it lies in $[0,\log2]$ since $Y_S$ also belongs to
the other observations. Thus $H(Y_S\mid (C_i)_i)$ differs from
$f(S)$ by at most the number of labels times $\log2$. This conditional
profile is an average of entropy profiles, hence almost entropic.
Apply the same construction to $k$ independent copies regarded as a
single observation at each label. The error bound stays fixed and
$f$ is multiplied by $k$. Divide by $k$ and take the limit.
\end{proof}

\begin{proposition}\label{negative}
If $H$ is approximable for either sign with arbitrary finite nonempty
integer sets, then the plane has almost entropic rank.
\end{proposition}
\begin{proof}
For any two different points $P,Q$ the path through $O$ gives
$I_f(P;Q)\eqc0$ by \eqref{signed} and \eqref{slack}. If their line
is $N$, the three paths $O,P,N$, $O,Q,N$ and $P,N,Q$ give
\[
                 f(PQ\mid N)\eqc0,\qquad f(N\mid PQ)\eqc0.
\]
Thus $f(N)\eqc f(P)+f(Q)$ for every pair on $N$. Comparing the
three pairs of any collinear triple forces the singleton values there
to agree up to $o(c)$. By (a), all points have a common value $u$
up to $o(c)$, where we take $u$ to be the value at a fixed point.
All lines have value $2u+o(c)$. A noncollinear triple $P,Q,R$ has
value $3u+o(c)$ by Lemma~\ref{noninc} with $N$ the line through $Q,R$,
since replacing $QR$ by $N$ changes any joint value by $o(c)$.

Here (b) controls the total rank. Every other point can be adjoined
to $b_1,b_2,b_3$ at cost $o(c)$, since it lies on one of their sides.
Thus the total value is $3u+o(c)$. Every set on a line containing
at least two points has value $2u+o(c)$ by the same argument with
a spanning pair. Every noncollinear set contains a
noncollinear triple. We have proved
\begin{equation}\label{recover}
                  f(S)\eqc u r(S)\qquad(S\subseteq\calP).
\end{equation}

It remains to prevent the scale from vanishing. Denote the two bottom
vertices by $O,T$ as in Section~\ref{graph}, and let $u,v$ be the two
singleton values from the respective copies. In the first copy,
for any line $N$,
\[
 h(N)-h(O)=2h(N\mid O)-D_h(O,N)\eqc4u-2c.
\]
Also $h(T)-h(N)\le D_h(N,T)\eqc c$, since $h(N\mid T)\ge0$.
Hence $h(T)-h(O)\lec4u-c$. The second copy gives
$h(O)-h(T)\lec4v-c$, so $u+v\gec c/2$. On a subsequence one fixed
copy has singleton value at least $c/5$. Divide \eqref{recover}
for that copy by its singleton value. Lemma~\ref{balance}, restriction
to the points and closedness of the almost entropic cone prove the
claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}\,(2)]
Given $w$, form the finite list of Lemma~\ref{list} and the graph $H$
of each plane. By Lemma~\ref{positive} and Proposition~\ref{negative},
$w\ne1$ if and only if at least one graph is approximable, for either
of the two signs and either choice of restrictions in the theorem.
If the positive graphs were computably enumerable, we could recognize
nonidentity by waiting for one graph from this finite list, allowing
isomorphism. Identity is already recognizable by enumerating products
of conjugates of defining relators and their inverses in the free
group. Running both tests would decide the word problem in $\Gamma$,
a contradiction.
\end{proof}

\topic{Verification and provenance}
The accompanying finite checks test the box counts, graph distances
and selected entropy identities. They do not verify the limiting
argument or the undecidability input. This paper was developed and
written with OpenAI Codex under Mack Grenfell's direction. It has
received no human mathematical review or peer review.

\end{document}